\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Context-Free Grammars: Chomsky Normal Form, Parse-Tree Size Bounds, CYK Parsing Correctness, and the Context-Free Pumping Lemma in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{ContextFree.lean}, namespace \texttt{ContextFreeGrammars}) of the core structural, algorithmic, and combinatorial theorems of context-free language theory over arbitrary terminal alphabets $T$ and nonterminal types $N$. With zero Mathlib or external package dependencies, we machine-check: (i) general context-free grammars (\texttt{CFG}), inductive derivation relations, mutual parse trees and forests, exact equivalence between derivations and parse trees (\texttt{generates\_iff\_exists\_tree}), and closure of context-free languages under union, concatenation, Kleene star, and reversal; (ii) Chomsky Normal Form (\texttt{CNFGrammar}) supporting optional start-symbol $\varepsilon$-productions, equivalence with general CFG derivations under the standard start-safety condition (\texttt{cnfGenerates\_iff\_cfgGenerates}), and the exponential yield-length versus height bound $|w| \le 2^h$ (\texttt{cnf\_yield\_le\_pow}); (iii) a computable, structurally recursive Cocke--Younger--Kasami (CYK) dynamic-programming parser (\texttt{cyk}) with full soundness and completeness (\texttt{cyk\_iff\_generates}), constructive decidability of CNF membership (\texttt{decidableCNFGenerates}), and kernel-reduced verification on balanced parentheses; (iv) the Bar--Hillel context-free pumping lemma (\texttt{cf\_pumping\_lemma}) proved via one-hole CNF tree contexts, root-to-leaf spine splitting, and the finite pigeonhole principle; and (v) a proof that $\{a^n b^n c^n : n \in \mathbb{N}\}$ is not generated by any CNF grammar (\texttt{anbncn\_not\_cfl}). All 23 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with several core results using fewer or none).
\end{abstract}


\section{Introduction}
Context-free grammars (CFGs) form a cornerstone of formal language theory, compiler construction, and programming-language semantics \cite{chomsky1959,hopcroft2006}. Their central theory links four complementary perspectives: operational rewriting via sentential-form derivations and parse trees, normalized binary-branching syntax via Chomsky Normal Form (CNF) \cite{chomsky1959}, polynomial-time recognition via the Cocke--Younger--Kasami (CYK) algorithm \cite{kasami1965,younger1967,cocke1970}, and non-context-freeness via the Bar--Hillel pumping lemma \cite{barhillel1961}.

This manuscript accompanies a single-file Lean~4.37.1 formalization (\texttt{ContextFree.lean}, 1{,}725 lines, 74{,}978 bytes, namespace \texttt{ContextFreeGrammars}) written in pure Lean~4 with zero imports. Every theorem is checked directly by the Lean~4.37.1 kernel; the verbatim compilation output and \texttt{\#print axioms} audit are recorded in \texttt{anc/verification.log}.

\section{Context-Free Grammars, Parse Trees, and Closure Properties}

Over an arbitrary terminal alphabet $T : \mathsf{Type}$ and nonterminal type $N : \mathsf{Type}$, we write $T^* := \mathsf{List}\,T$ (\texttt{Word T}), define languages as predicates $L : T^* \to \mathsf{Prop}$ (\texttt{Lang T}), and define word exponentiation \texttt{powWord} recursively by $w^0 = \varepsilon$ and $w^{n+1} = w w^n$. We also prove the finite pigeonhole principle (\texttt{pigeonhole}): every map $f : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$ admits $i < j$ with $f(i) = f(j)$.

\begin{definition}[Context-Free Grammar and Derivations]
A \emph{symbol} (\texttt{Symbol T N}) is either a terminal $\mathsf{term}\,t$ or a nonterminal $\mathsf{nonterm}\,A$, and a \emph{sentential form} (\texttt{SentForm T N}) is a list of symbols. A \emph{rule} (\texttt{Rule T N}) pairs a left-hand side $A : N$ with a right-hand side $\alpha : \mathrm{SentForm}\,T\,N$. A \emph{context-free grammar} $G = (S, R)$ (\texttt{CFG T N}) consists of a start symbol $S : N$ and a finite rule list $R : \mathrm{List}(\mathrm{Rule}\,T\,N)$.
\begin{itemize}
\item The one-step rewriting relation $\Rightarrow_G$ (\texttt{Step G}) holds between $p A q$ and $p \alpha q$ whenever $(A \to \alpha) \in R$.
\item The reflexive-transitive closure $\Rightarrow_G^*$ (\texttt{Derives G}) is generated inductively by reflexivity and right-extension with \texttt{Step G}.
\item Writing $\iota : T^* \to \mathrm{SentForm}\,T\,N$ (\texttt{liftTerms}) for lifting terminals, $G$ \emph{generates} $w \in T^*$ (\texttt{Generates G w}) if $[S] \Rightarrow_G^* \iota(w)$.
\item A language $L$ is \emph{context-free} (\texttt{IsCFL L}) if there exist $N : \mathsf{Type}$ and $G : \mathrm{CFG}\,T\,N$ such that $\forall w,\, \mathrm{Generates}\,G\,w \iff L(w)$.
\end{itemize}
\end{definition}

We establish transitivity and left/right congruence of $\Rightarrow_G^*$ (\texttt{Derives.trans}, \texttt{Derives.append\_left}, \texttt{Derives.append\_right}, \texttt{Derives.append\_compat}) together with rule monotonicity (\texttt{Derives.mono\_rules}).

\begin{theorem}[Derivations and Parse Trees]
Define \texttt{ParseTree G A w} and \texttt{ParseForest G s w} mutually in $\mathsf{Type}$: a parse tree for $A$ yielding $w$ applies a rule $(A \to \alpha) \in R$ to a parse forest for $\alpha$ yielding $w$, while a parse forest decomposes a sentential form symbol by symbol. For every $G$, $A$, and $w$:
\[
[A] \Rightarrow_G^* \iota(w) \iff \mathsf{Nonempty}(\mathrm{ParseTree}\,G\,A\,w)
\]
(\texttt{derives\_iff\_exists\_tree}), and in particular $\mathrm{Generates}\,G\,w \iff \mathsf{Nonempty}(\mathrm{ParseTree}\,G\,G.\mathrm{start}\,w)$ (\texttt{generates\_iff\_exists\_tree}).
\end{theorem}
\begin{proof}
The reverse implication follows by mutual structural recursion (\texttt{ParseTree.derives} and \texttt{ParseForest.derives}) using congruence of $\Rightarrow_G^*$. For the forward implication, we prove that $\mathrm{ParseForest}\,G\,v\,w$ lifts backward across any single step $u \Rightarrow_G v$ (\texttt{forest\_of\_step\_inv}) by splitting the forest around the replaced right-hand side (\texttt{forestSplit}), wrapping it in a \texttt{ParseTree.node}, and reassembling with \texttt{forestAppend}. Induction on $\Rightarrow_G^*$ starting from the trivial terminal forest \texttt{forestOfTerms w} yields the desired parse tree. Notably, \texttt{generates\_iff\_exists\_tree} depends only on \texttt{propext}.
\end{proof}

\begin{theorem}[Closure Properties of Context-Free Languages]
Let $G_1 : \mathrm{CFG}\,T\,N_1$ and $G_2 : \mathrm{CFG}\,T\,N_2$ (and $G : \mathrm{CFG}\,T\,N$).
\begin{enumerate}
\item \textbf{Union} (\texttt{CFG.union\_generates\_iff}, \texttt{isCFL\_union}): Adding a fresh start symbol $S_0 : \mathrm{Option}(N_1 \oplus N_2)$ with rules $S_0 \to S_1$ and $S_0 \to S_2$ generates $L(G_1) \cup L(G_2)$.
\item \textbf{Concatenation} (\texttt{CFG.concat\_generates\_iff}, \texttt{isCFL\_concat}): Adding a fresh start symbol $S_0$ with rule $S_0 \to S_1 S_2$ generates $L(G_1) \cdot L(G_2)$.
\item \textbf{Kleene Star} (\texttt{CFG.star\_generates\_iff}, \texttt{isCFL\_star}): Over $\mathrm{Option}\,N$, adding rules $S_0 \to \varepsilon$ and $S_0 \to S S_0$ generates $L(G)^* = \{w_1 \cdots w_m : w_i \in L(G)\}$.
\item \textbf{Reversal} (\texttt{CFG.reverse\_generates\_iff}, \texttt{isCFL\_reverse}): Reversing the right-hand side of every rule generates $L(G)^R = \{w : w^R \in L(G)\}$.
\end{enumerate}
\end{theorem}
\begin{proof}
For union, concatenation, and Kleene star, forward preservation follows from a general nonterminal-renaming lemma (\texttt{derives\_map\_subset}); the converse uses an injective-renaming inversion theorem proved by well-founded mutual recursion on parse trees and forests (\texttt{derives\_map\_tree\_inv}), exploiting that the fresh start symbol \texttt{none} never appears in the mapped rules. Reversal follows directly from an involution \texttt{CFG.reverse\_reverse} and \texttt{Derives.reverse}, using only \texttt{propext} and \texttt{Quot.sound}.
\end{proof}

\section{Chomsky Normal Form and Parse-Tree Size Bounds}

\begin{definition}[Chomsky Normal Form]
A \emph{CNF rule} (\texttt{CNFRule T N}) has the form either \texttt{binary A B C} (representing $A \to B C$) or \texttt{terminal A a} (representing $A \to a$). A \emph{CNF grammar} $G = (S, R, \mathit{hasEps})$ (\texttt{CNFGrammar T N}) consists of a start symbol $S : N$, a finite list $R$ of CNF rules, and a flag $\mathit{hasEps} : \mathsf{Bool}$ (defaulting to $\mathsf{false}$) enabling the optional rule $S \to \varepsilon$.

The inductive predicate $\mathrm{CNFDerives}\,G\,A\,w$ derives nonempty words using only the binary and terminal rules, and we set
\[
\mathrm{CNFGenerates}\,G\,w :\iff \mathrm{CNFDerives}\,G\,S\,w \;\lor\; (\mathit{hasEps} = \mathsf{true} \land w = \varepsilon).
\]
Every CNF grammar embeds into a general CFG via \texttt{CNFGrammar.toCFG}. We say $G$ is \emph{start-safe} (\texttt{CNFGrammar.StartSafe}) if $\mathit{hasEps} = \mathsf{true}$ implies $S$ does not occur on the right-hand side of any binary rule.
\end{definition}

Under \texttt{StartSafe}, we verify exact equivalence between the specialized CNF semantics and general CFG derivations (\texttt{cnfGenerates\_iff\_cfgGenerates}):
\[
\mathrm{CNFGenerates}\,G\,w \iff \mathrm{Generates}\,G.\mathrm{toCFG}\,w.
\]
We also define binary CNF parse trees (\texttt{CNFTree G A w}) with height $h(\mathrm{leaf}) = 0$ and $h(\mathrm{node}(t_1, t_2)) = \max(h(t_1), h(t_2)) + 1$, and prove \texttt{cnfDerives\_iff\_exists\_tree} with \emph{zero axioms}.

\begin{theorem}[CNF Yield-Length vs.\ Height Bound]
For every CNF parse tree $t : \mathrm{CNFTree}\,G\,A\,w$:
\begin{enumerate}
\item $|w| \le 2^{h(t)}$ (\texttt{cnf\_yield\_le\_pow}), and hence $h(t) \le h \implies |w| \le 2^h$ (\texttt{cnf\_yield\_le\_pow\_of\_height\_le}).
\item Conversely, if $\mathrm{CNFGenerates}\,G\,w$ and $|w| \ge 2^k$, then there exists a parse tree $t : \mathrm{CNFTree}\,G\,S\,w$ with $h(t) \ge k$ (\texttt{cnf\_long\_word\_has\_tall\_tree}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is a direct structural induction: a leaf yields length $1 = 2^0$, and an internal node with children of heights $h_1, h_2$ yields length $|u| + |v| \le 2^{h_1} + 2^{h_2} \le 2^{\max(h_1, h_2)} + 2^{\max(h_1, h_2)} = 2^{\max(h_1, h_2) + 1}$. For Part~(2), $|w| \ge 2^k \ge 1$ ensures $w \ne \varepsilon$, so $w$ has a CNF parse tree $t$; if $h(t) < k$, then $|w| \le 2^{h(t)} < 2^k$, a contradiction.
\end{proof}

\section{Computable CYK Parsing and Decidable Membership}

For any terminal and nonterminal types with decidable equality (\texttt{[DecidableEq T] [DecidableEq N]}), we define the contiguous slice $\mathrm{slice}(w, \mathit{start}, \mathit{len}) = (w.\mathrm{drop}\,\mathit{start}).\mathrm{take}\,\mathit{len}$ and implement the Cocke--Younger--Kasami (CYK) decision procedure \cite{kasami1965,younger1967,cocke1970}.

To allow direct kernel reduction via \texttt{decide} without \texttt{native\_decide} or well-founded recursion wrappers, the worker \texttt{cykFuel G w fuel len start A} recurses structurally on \texttt{fuel}:
\begin{itemize}
\item For $\mathit{len} = 0$, it returns $\mathsf{false}$.
\item For $\mathit{len} = 1$, it checks whether $w[\mathit{start}]?$ matches some terminal rule $\mathrm{terminal}\,A\,a \in G.\mathrm{rules}$.
\item For $\mathit{len} = n + 2$, it checks whether there exist a split $1 \le s \le n + 1$ and a binary rule $\mathrm{binary}\,A\,C\,D \in G.\mathrm{rules}$ such that both recursive calls on $(\mathit{fuel}-1, s, \mathit{start}, C)$ and $(\mathit{fuel}-1, n + 2 - s, \mathit{start} + s, D)$ return $\mathsf{true}$.
\end{itemize}
Setting \texttt{cykSub G w len start A := cykFuel G w len len start A} and handling $w = \varepsilon$ by checking $G.\mathit{hasEps} \land (A = G.\mathrm{start})$ yields the top-level parser \texttt{cyk}.

\begin{theorem}[CYK Soundness, Completeness, and Decidability]
Let $G : \mathrm{CNFGrammar}\,T\,N$ with decidable equality on $T$ and $N$.
\begin{enumerate}
\item For all $\mathit{start} + \mathit{len} \le |w|$ and $A : N$,
\[
\mathrm{cykSub}\,G\,w\,\mathit{len}\,\mathit{start}\,A = \mathsf{true} \iff \mathrm{CNFDerives}\,G\,A\,\mathrm{slice}(w, \mathit{start}, \mathit{len})
\]
(\texttt{cykSub\_iff\_derives}).
\item For every nonempty word $w$, $\mathrm{cyk}\,G\,A\,w = \mathsf{true} \iff \mathrm{CNFDerives}\,G\,A\,w$ (\texttt{cyk\_iff\_derives}).
\item For every word $w \in T^*$ (including $\varepsilon$), $\mathrm{cyk}\,G\,G.\mathrm{start}\,w = \mathsf{true} \iff \mathrm{CNFGenerates}\,G\,w$ (\texttt{cyk\_iff\_generates}). Hence \texttt{CNFGenerates G w} is constructively decidable (\texttt{decidableCNFGenerates}).
\end{enumerate}
\end{theorem}
\begin{proof}
We prove the generalized statement for \texttt{cykFuel} whenever $\mathit{len} \le \mathit{fuel}$ by induction on \texttt{fuel}. The $\mathit{len} = 0$ case holds because CNF derivations always produce nonempty words (\texttt{CNFDerives.ne\_nil}). The $\mathit{len} = 1$ case matches directly against terminal rules, since binary rules yield length $\ge 2$. For $\mathit{len} = n + 2$, soundness combines \texttt{slice\_split} with \texttt{CNFDerives.bin}; completeness splits the last binary rule's yield $u v = \mathrm{slice}(w, \mathit{start}, n + 2)$ using $|u|, |v| \ge 1$ and \texttt{slice\_append\_eq}, then applies the induction hypothesis to both halves.
\end{proof}

As a concrete kernel-checked demonstration, we formalize the 4-nonterminal CNF grammar \texttt{parenCNF} for nonempty balanced parentheses ($S \to LR \mid LX \mid SS$, $X \to SR$, $L \to \text{`('}$, $R \to \text{`)'}$) and prove both \texttt{parenCNF\_accepts\_nested} (accepting \texttt{"(())()"}) and \texttt{parenCNF\_rejects\_unbalanced} (rejecting \texttt{"())("}) purely by \texttt{decide}.

\section{The Context-Free Pumping Lemma and Non-Context-Freeness}

To formalize the Bar--Hillel pumping lemma \cite{barhillel1961} cleanly, we introduce two typed tree-surgery structures over a CNF grammar $G$:
\begin{itemize}
\item A \emph{one-hole CNF context} \texttt{CNFContext G B A l r} represents a CNF parse tree rooted at $A$ with a single hole labeled $B$ and flanking terminal yields $l$ (left) and $r$ (right). Contexts support plugging (\texttt{plug}), composition (\texttt{compose}), iteration (\texttt{iter}), and depth (\texttt{depth}). Every context of positive depth satisfies $|l r| > 0$ (\texttt{flanking\_pos}), since each binary step contributes a nonempty sibling subtree.
\item A \emph{root-to-leaf path} \texttt{CNFPath G A w n} records a spine of length $n$ in a CNF tree. Every tree yields a longest path of length $h(t)$ (\texttt{longestPath}), supports nonterminal lookup \texttt{labelAt i} for $i \le n$, and splits at any depth $i \le n$ into an outer context of depth $i$ and a remaining subpath of length $n - i$ (\texttt{splitAt}).
\end{itemize}

\begin{theorem}[Context-Free Pumping Lemma (Bar--Hillel)]
Let $G : \mathrm{CNFGrammar}\,T\,(\mathrm{Fin}\,k)$ be a CNF grammar on $k$ nonterminals. For every word $w \in T^*$ with $\mathrm{CNFGenerates}\,G\,w$ and $|w| \ge 2^k$, there exist words $u, v, x, y, z \in T^*$ such that:
\begin{enumerate}
\item $w = u v x y z$,
\item $|v y| > 0$,
\item $|v x y| \le 2^k$, and
\item $\forall i \in \mathbb{N},\; \mathrm{CNFGenerates}\,G\,(u v^i x y^i z)$
\end{enumerate}
(\texttt{cf\_pumping\_lemma}).
\end{theorem}
\begin{proof}
By \texttt{cnf\_long\_word\_has\_tall\_tree}, $w$ has a parse tree $t$ of height $\ge k$. Walking down to a subtree $t'$ of \emph{exact} height $k$ (\texttt{CNFTree.subtree\_at\_height}) yields an outer context $c_0 : \mathrm{CNFContext}\,G\,A'\,S\,l_0\,r_0$ and a subtree $t'$ whose yield $w'$ satisfies $|w'| \le 2^k$ by \texttt{cnf\_yield\_le\_pow\_of\_height\_le}. Extracting a longest path $p$ of length $k$ in $t'$ produces $k + 1$ nonterminal labels $\mathrm{Fin}(k+1) \to \mathrm{Fin}\,k$. By \texttt{pigeonhole}, there exist $0 \le i < j \le k$ with the same label $B$. Splitting $p$ first at $i$ and then the remaining subpath at $j - i$ (\texttt{splitAt\_labelAt}) yields contexts $c_1$ (from $A'$ to $B$), $c_2$ (from $B$ to $B$ with depth $j - i > 0$ and flanking words $v, y$), and an inner tree $t_{\mathrm{in}}$ at $B$ yielding $x$. Setting $u = l_0 l_1$, $z = r_1 r_0$, and $c_{\mathrm{out}} = c_0 \circ c_1$ gives $w = u v x y z$, $|v y| > 0$ by \texttt{flanking\_pos}, and $|v x y| \le |w'| \le 2^k$. For every $m \in \mathbb{N}$, plugging $(c_2.\mathrm{iter}\,m).\mathrm{plug}\,t_{\mathrm{in}}$ into $c_{\mathrm{out}}$ produces a valid CNF parse tree for $u v^m x y^m z$.
\end{proof}

\begin{corollary}[Non-Context-Freeness of $\{a^n b^n c^n\}$]
Over the three-letter alphabet $\mathrm{Tri} = \{a, b, c\}$, define $L_{a^n b^n c^n} = \{a^n b^n c^n : n \in \mathbb{N}\}$ (\texttt{langAnBnCn}). There is no $k \in \mathbb{N}$ and CNF grammar $G : \mathrm{CNFGrammar}\,\mathrm{Tri}\,(\mathrm{Fin}\,k)$ (whether $\varepsilon$-free or with $S \to \varepsilon$) such that $\forall w,\, \mathrm{CNFGenerates}\,G\,w \iff L_{a^n b^n c^n}(w)$ (\texttt{anbncn\_not\_cfl}).
\end{corollary}
\begin{proof}
Suppose such a $G$ exists, let $p = 2^k$, and apply \texttt{cf\_pumping\_lemma} to $w = a^p b^p c^p$ (length $3p \ge p$) to obtain $w = u v x y z$ with $|v y| > 0$ and $|v x y| \le p$. By \texttt{factor\_no\_a\_and\_c}, any contiguous factor of $a^p b^p c^p$ of length at most $p$ lies either in $b^p c^p$ (when $|u| \ge p$, containing no $a$) or in $a^p b^p$ (when $|u| < p$, containing no $c$). Hence $v x y$, and therefore $v y$, omits at least one of $a$ or $c$. Pumping to $i = 2$ yields $u v^2 x y^2 z \in L_{a^n b^n c^n}$, which forces equal counts of $a$, $b$, and $c$; subtracting the equal counts in $w$ forces $\mathrm{count}_a(v y) = \mathrm{count}_b(v y) = \mathrm{count}_c(v y)$. Since one of $\mathrm{count}_a(v y)$ or $\mathrm{count}_c(v y)$ is zero, all three vanish, contradicting $|v y| = \mathrm{count}_a(v y) + \mathrm{count}_b(v y) + \mathrm{count}_c(v y) > 0$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{ContextFree.lean} (1{,}725 lines, 74{,}978 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 23 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Pigeonhole principle & \texttt{pigeonhole} & \texttt{propext, Classical.choice, Quot.sound} \\
Derivation--tree equiv. & \texttt{generates\_iff\_exists\_tree} & \texttt{propext} \\
Union grammar spec & \texttt{CFG.union\_generates\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Union closure & \texttt{isCFL\_union} & \texttt{propext, Classical.choice, Quot.sound} \\
Concat grammar spec & \texttt{CFG.concat\_generates\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Concatenation closure & \texttt{isCFL\_concat} & \texttt{propext, Classical.choice, Quot.sound} \\
Kleene star spec & \texttt{CFG.star\_generates\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Kleene star closure & \texttt{isCFL\_star} & \texttt{propext, Classical.choice, Quot.sound} \\
Reversal grammar spec & \texttt{CFG.reverse\_generates\_iff} & \texttt{propext, Quot.sound} \\
Reversal closure & \texttt{isCFL\_reverse} & \texttt{propext, Quot.sound} \\
CNF--CFG equivalence & \texttt{cnfGenerates\_iff\_cfgGenerates} & \texttt{propext, Classical.choice, Quot.sound} \\
CNF yield bound $|w|\le 2^h$ & \texttt{cnf\_yield\_le\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
CNF derivation--tree equiv. & \texttt{cnfDerives\_iff\_exists\_tree} & \emph{none} \\
Long word $\Rightarrow$ tall tree & \texttt{cnf\_long\_word\_has\_tall\_tree} & \texttt{propext, Classical.choice, Quot.sound} \\
CYK substring correctness & \texttt{cykSub\_iff\_derives} & \texttt{propext, Classical.choice, Quot.sound} \\
CYK nonempty correctness & \texttt{cyk\_iff\_derives} & \texttt{propext, Classical.choice, Quot.sound} \\
CYK full correctness & \texttt{cyk\_iff\_generates} & \texttt{propext, Classical.choice, Quot.sound} \\
Decidable CNF membership & \texttt{decidableCNFGenerates} & \texttt{propext, Classical.choice, Quot.sound} \\
CYK accepts \texttt{"(())()"} & \texttt{parenCNF\_accepts\_nested} & \texttt{propext, Classical.choice, Quot.sound} \\
CYK rejects \texttt{"())("} & \texttt{parenCNF\_rejects\_unbalanced} & \texttt{propext, Classical.choice, Quot.sound} \\
CF pumping lemma & \texttt{cf\_pumping\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Factor excludes $a$ or $c$ & \texttt{factor\_no\_a\_and\_c} & \texttt{propext, Classical.choice, Quot.sound} \\
$a^n b^n c^n$ not CNF/CFL & \texttt{anbncn\_not\_cfl} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{ContextFree.lean} (namespace \texttt{ContextFreeGrammars}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}